\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs,enumitem}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.95in,centering,headsep=17pt]{geometry}
\usepackage{microtype}
\DisableLigatures[-]{encoding=T1,family=lmtt}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding={T1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{22,59,91}
\usepackage[unicode,colorlinks,allcolors=linkblue,bookmarksnumbered=true,
  pdfauthor={Keshav Srinivasan},
  pdftitle={Proof of Soare's Conjecture},
  pdfsubject={Computability theory and the lattice of computably enumerable sets}]{hyperref}
\usepackage{bookmark}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,
  topsep=4pt,itemsep=2pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.8em,topsep=4pt,itemsep=2pt,parsep=0pt}
\newcommand{\E}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\D}{\varnothing}
\newcommand{\zeropp}{\boldsymbol{0''}}
\newcommand{\leT}{\leq_{\mathrm T}}
\newcommand{\eqT}{\equiv_{\mathrm T}}
\newcommand{\substar}{\subseteq^{*}}
\newcommand{\eqstar}{=^{*}}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\child}[2]{#1^{\smallfrown}\!\langle #2\rangle}
\newcommand{\nt}{\mathord{\ast}}
\newcommand{\opp}[1]{\overline{#1}}
\newcommand{\code}[1]{\textnormal{\small\ttfamily\detokenize{#1}}}
\newcommand{\yes}{\mathsf{yes}}
\newcommand{\no}{\mathsf{no}}
\DeclareMathOperator{\Hit}{Hit}
\DeclareMathOperator{\Scan}{Scan}
\DeclareMathOperator{\Probe}{Probe}
\DeclareMathOperator{\Through}{Through}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\FIN}{Fin}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\leanfile}{\code{Soare.lean}}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\@title\end{center}}
\makeatother
\title{Proof of Soare's Conjecture}
\author{Keshav Srinivasan}
\address{Department of Mathematical Sciences, Yeshiva University,
  215 Lexington, New York, NY 10016, USA}
\email{ksrinivasan@gwu.edu}
\date{December 24, 2026}

\begin{document}
\begin{abstract}
Soare's Conjecture, a 30-year-old open problem in computability theory,
states that for every coinfinite low$_2$ computably enumerable set $A$,
the lattice of c.e. supersets of $A$ modulo finite differences is
isomorphic to the lattice of all c.e. sets modulo finite differences.
We prove Soare's Conjecture, showing further that both directions of
the isomorphism have index maps computable in $\boldsymbol{0''}$. We give an
end-to-end formalization of the proof of Soare's Conjecture in Lean
with no extra axioms. In the final part of the paper, we discuss some
consequences of our result.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $\E$ be the lattice of computably enumerable subsets of $\omega$
under inclusion. For a c.e. set $A$, let $\LL(A)=[A,\omega]$ in $\E$.
Write $X\substar Y$ if $X\setminus Y$ is finite and $X\eqstar Y$ if
$X\substar Y$ and $Y\substar X$. The quotients of $\E$ and $\LL(A)$
by $\eqstar$ are denoted by $\E^*$ and $\LL^*(A)$. We write $[X]$ for
the class of $X$ in the appropriate quotient.

If $A$ is coinfinite and computable, a computable bijection from
$\omega\setminus A$ onto $\omega$ identifies $\LL(A)$ with $\E$.
Soare~\cite{Soare82} proved that if $A$ is coinfinite and low, i.e.,
$A'\eqT\D'$, then $\LL^*(A)$ is effectively isomorphic to $\E^*$.
Soare's Conjecture asks whether the two quotient lattices are still
isomorphic if the lowness hypothesis is imposed on the second jump.
Recall that $A$ is \emph{low$_2$} if $A''\eqT\D''$.

We prove the conjecture and show that both directions of the
isomorphism have index maps computable in $\zeropp$, the degree of
$\D''$. Fix a standard enumeration $(W_e)_{e\in\omega}$ of the c.e.
sets. We follow Cholak and Epstein~\cite[\S1]{CE} in measuring
complexity on the quotients.

\begin{theorem}\label{thm:main}
Let $A$ be a coinfinite low$_2$ c.e. set. There is a lattice
isomorphism $J\colon\LL^*(A)\longrightarrow\E^*$ and there are total
functions $F,G\leT\D''$ such that, for every $e$,
\begin{equation}\label{eq:main}
  J([A\cup W_e])=[W_{F(e)}],\qquad
  J^{-1}([W_e])=[W_{G(e)}],\qquad A\subseteq W_{G(e)}.
\end{equation}
\end{theorem}

Thus the isomorphism is $\Delta^0_3$. The inverse laws concern
classes of sets. In particular, there is no requirement that $F$ and
$G$ be inverse permutations of the indices. The assertion is for each
fixed $A$, with no uniformity in an index for $A$ alone.

Cholak, Downey and Greenberg~\cite[Conjecture~1.1]{CDG} attribute
the conjecture to Soare and others and trace the question to
Soare's 1987 book~\cite{Soare87}. Thirty years ago, Harrington and
Soare~\cite[Theorem~1.8]{HS} announced the $\Delta^0_3$ conclusion,
attributing it to Harrington, Lachlan, Maass and Soare and citing
a work in preparation. Cholak, Downey and Greenberg discuss the
absence of a published proof in~\cite[\S1]{CDG}. The proof here
is independent of that announcement.

\subsection*{Earlier results}
An isomorphism is effective if the index maps can be chosen computable.
Maass~\cite[Theorem~1.2]{Maass} characterized the
coinfinite c.e. sets $A$ for which the isomorphism is effective by
the condition
\[
             \{e: W_e\setminus A\text{ is finite}\}\in\Sigma^0_2,
\]
usually expressed by saying that $\overline A$ is semilow$_{1.5}$.
Cholak~\cite{Cholak} obtained an isomorphism assuming that $A$ has
the outer splitting property and that $\overline A$ is semilow$_2$,
meaning that this same index set is computable in $\D''$. Lowness at the second jump ensures this bound, since finiteness of
$W_e\setminus A$ is $\Sigma^0_2(A)$. Cholak and Shore showed that a
low$_2$ c.e. set can fail the outer splitting property
(see~\cite[\S4]{DJS}).

Another approach is to ask which intervals must occur inside
$\LL^*(A)$. Lachlan~\cite{Lachlan} proved that every coinfinite
low$_2$ c.e. set has a maximal superset. Thus $\LL^*(A)$ has a
coatom. Cholak, Downey and Greenberg~\cite[Theorems~1.2 and~1.3]{CDG}
proved that $A$ has an atomless hyperhypersimple superset, and more
generally that every $\Sigma^0_3$ Boolean algebra occurs as
$\LL^*(H)$ for some c.e. $H\supseteq A$. Theorem~\ref{thm:main}
determines the whole interval above $[A]$.

\subsection*{The timing problem}
The obstacle identified in \cite[\S1]{CDG} already arises with two
c.e. sets. Suppose we want to use numbers in $W_e\setminus W_b$
outside $A$. When $x$ enters $W_e$, we may see neither $x\in W_b$
nor $x\in A$. While we wait for evidence that $x$ will stay out of
$A$, it may enter $W_b$. Recognizing after the fact that the
approximation to $A$ was correct when $x$ entered $W_e$ does not
restore the lost opportunity.

We use the two-sided state method of Harrington and Soare~\cite{HS}.
On each side some membership bits are supplied by the given enumeration
and the others are under our control. A finite game determines when a
guess about membership patterns puts us at risk of being unable to
respond to a later enumeration. In that case we may act on $x$
immediately, however large it is relative to the evidence for the
guess. We restrict such actions by keeping track of \emph{smaller}
numbers used previously. At a stage correct about $A$ through $x$,
all smaller numbers still outside $A$ will stay outside it. This
observation is what makes the same restriction effective both in
limiting erroneous actions and in permitting necessary ones.

A second difficulty is that acting on an opportunity can deprive the
very strategy that acted of future evidence. We use a family of copies
of each guess. Assuming that every copy has bounded evidence, we
obtain a total search relative to $A$ that serves all copies through
a given bound at once. Domination then makes the evidence unbounded
at one of those copies. This argument is the main step in choosing
the branch in Section~\ref{sec:branch}. Section~\ref{sec:iso} uses
this branch to obtain the isomorphism and its two index maps.

\subsection*{Consequences and formalization}
Section~\ref{sec:consequences} shows that every upper lattice
$\LL^*(A)$ in Theorem~\ref{thm:main} can be realized in every c.e.
degree. This proves the low$_2$ case of Harrington's conjecture
without a comparison of jumps. We also show that every
hyperhypersimple set can be carried by a $\Delta^0_3$-automorphism
of $\E$ to a superset of $A$. A single automorphism suffices for
any prescribed finite family of hyperhypersimple sets.

Section~\ref{sec:lean} describes an end-to-end formalization of
Theorem~\ref{thm:main} in Lean~4 with no extra axioms. It includes
the complexity bounds in both directions. The consequences in
Section~\ref{sec:consequences} are proved separately here.

\section{The reduction to patterns and the bound from lowness}\label{sec:bound}

Put $D_0=\omega\setminus A$ and $D_1=\omega$. On side~$i$ we work
with the traces $W\cap D_i$ of c.e. sets $W$. The trace on $D_0$
determines a superset of $A$ uniquely, and its inverse is obtained by
adjoining $A$. We will construct a sequence of pairs of c.e. sets
$(U_m,V_m)_{m\in\omega}$. Write $S_m^0=U_m$ and $S_m^1=V_m$.
For $x\in D_i$, its pattern of length $n$ is
\[
             \rho^i_n(x)=\{m<n:x\in S_m^i\}.
\]
The following criterion isolates what the construction must achieve.

\begin{lemma}\label{lem:criterion}
Suppose that, for all $e$,
\begin{equation}\label{eq:exhaust}
     U_{2e}\cap D_0\eqstar W_e\cap D_0,
     \qquad V_{2e+1}\eqstar W_e,
\end{equation}
and, for all $n$ and $v\subseteq\{m:m<n\}$,
\begin{equation}\label{eq:patterns}
   |\{x\in D_0:\rho^0_n(x)=v\}|=\infty
   \quad\Longleftrightarrow\quad
   |\{x\in D_1:\rho^1_n(x)=v\}|=\infty .
\end{equation}
Then $[A\cup U_m]\mapsto[V_m]$ defines an isomorphism
$\LL^*(A)\cong\E^*$. If indices for the two lists can be obtained
from $m$ using $\D''$, this isomorphism satisfies
\eqref{eq:main} with $F,G\leT\D''$.
\end{lemma}

\begin{proof}
Take $n>\max\{a,b\}$. The failure of
$A\cup U_a\substar A\cup U_b$ means that infinitely many $x\in D_0$
have $a\in\rho_n^0(x)$ and $b\notin\rho_n^0(x)$. There are only
finitely many such patterns, so one occurs infinitely often.
By~\eqref{eq:patterns} this is equivalent to the failure of
$V_a\substar V_b$. Thus
\[
       A\cup U_a\substar A\cup U_b
       \quad\Longleftrightarrow\quad V_a\substar V_b .
\]
Mutual inclusion gives well-definedness and injectivity, and
\eqref{eq:exhaust} gives exhaustiveness on both sides. An order
isomorphism preserves least upper and greatest lower bounds, here
represented by union and intersection. For the forward map take an
index for $V_{2e}$. For the inverse take an index for $A\cup U_{2e+1}$,
using a fixed c.e. index for $A$.
\end{proof}

\subsection{A bound for total searches}
Fix increasing computable stage approximations $(A_s)$ and
$(W_{e,s})$, uniform in $e$. We use the following form of the
domination property of low$_2$ sets, also used in~\cite{CDG}.
The stage bound in the statement will ensure that the construction
only consults its own past.

\begin{lemma}\label{lem:dom}
There is a computable array $p_s(k)\le s$ with a finite limit $p(k)$
for each $k$ such that, for every uniformly oracle-decidable predicate
$R^X(k,u)$,
\begin{equation}\label{eq:dom}
 \bigl(\forall k\,\exists u\ R^A(k,u)\bigr)
 \quad\Longrightarrow\quad
 \bigl(\forall^{\infty} k\,\exists u\le p(k)\ R^A(k,u)\bigr).
\end{equation}
Here $\forall^{\infty}$ means for all sufficiently large arguments.
\end{lemma}

\begin{proof}
Let $T^X(e,k,t)$ mean that program $e$ with oracle $X$ accepts
$(k,u)$ for some $u\le t$ within $t$ steps. This is a bounded
oracle test, monotone in $t$ for fixed $X$. Put
\[
         \Tot^A=\{e:\forall k\,\exists t\ T^A(e,k,t)\}.
\]
Since $\Tot^A$ is $\Pi^0_2(A)$, it is computable in $A''$ and hence
in $\D''$. Applying the limit lemma twice, choose Boolean functions
$B\leT\D'$ and computable $b$ such that
\[
       \mathbf 1_{\Tot^A}(e)=\lim_t B(e,t),
       \qquad B(e,t)=\lim_s b(e,t,s).
\]
For each application, a computation relative to a jump can be simulated
for a bounded time with the corresponding stage approximation to the
jump. On a fixed input the true computation uses finitely many bits,
all eventually correct.

Define $p(k)$ to be the least $t\ge k$ satisfying
\begin{equation}\label{eq:p}
   (\forall e\le k)\bigl[B(e,t)=1\ \Longrightarrow\ T^A(e,k,t)\bigr].
\end{equation}
All sufficiently large $t$ work, by convergence of the finitely many
guesses and monotonicity of $T^A$. To compute $p_s(k)$, search
$k\le t\le s$ in order using $b(e,t,s)$ and $A_s$ in place of
$B(e,t)$ and $A$. Return $0$ if the search fails. For each fixed
$k,t$ the test stabilizes. In particular it stabilizes for every
$t$ up to the least successful one, so $p_s(k)\to p(k)$.

If the antecedent of~\eqref{eq:dom} holds, choose $e$ accepting
exactly the positive instances of $R^X$. Then $e\in\Tot^A$.
For all sufficiently large $k$, we have $e\le k$ and
$B(e,p(k))=1$, since $p(k)\ge k$. Equation~\eqref{eq:p} now
supplies the desired witness.
\end{proof}

Only the computable array $p_s(k)$ enters the stage algorithm. The
proof uses its limit twice, once for each of the searches defined in
Section~\ref{sec:observations}. In both uses the predicate is monotone
in $u$, so we may test $u=p(k)$ itself.

\section{A finite game and the tree of guesses}\label{sec:game}

A state is a membership pattern on a finite list of paired sets.
A label $i$ predicts that only finitely many numbers on side $i$
will end in the labeled state. The game identifies positions
from which the other color can force a label $i$ to persist.
If we can keep infinitely many numbers on side $i$ in such
positions, we can contradict the prediction.

\subsection{Safety}
Give each coordinate one of two colors, $0$ and $1$. Identify a
state $v$ with the pair $(v_0,v_1)$ of its sets of positive coordinates
of each color. For $i\in\{0,1\}$ write $\opp i=1-i$. A move of
color $i$ enlarges $v_i$ and leaves $v_{\opp i}$ fixed. The identity
is allowed unless the move is required to be strict. Order states
by componentwise inclusion.

A labeling assigns to every state a value in $\{\nt,0,1\}$.
The label $\nt$ is neutral. A label $i$ places an obligation on
color $i$ to make a strict move. The opponent may add bits of color
$\opp i$ at any time.

\begin{definition}\label{def:safe}
A collection of states is \emph{closed for $i$} if, from each member,
every move of color $\opp i$ stays in the collection and, whenever
the member has label $i$, some strict move of color $i$ stays in the
collection. A state is \emph{$i$-safe} if it belongs to such a
collection. An \emph{$i$-witness} is a state labeled $i$ from which
every move of color $i$, including the identity, leads to an
$i$-unsafe state.
\end{definition}

The union of the collections closed for $i$ is itself closed for $i$.
One can compute it by finite search. Equivalently, a state is
$i$-safe if every strict opposing move leads to an $i$-safe state
and, if the label is $i$, some strict $i$-move leads to an $i$-safe
state. For sufficiency, adjoin the state to the union. From an
$i$-safe state we can reach an $i$-safe state with label different
from $i$ by a single $i$-move. Indeed, choose a maximal $i$-safe
state reachable by such a move.

\begin{lemma}[The two colors]\label{lem:colors}
From an $i$-unsafe state a move of color $\opp i$ reaches an
$i$-witness. Every state is safe for at least one color.
\end{lemma}

\begin{proof}
Among the $i$-unsafe states reachable by an opposing move choose
a maximal one, $w$. All strict opposing moves from $w$ lead to
$i$-safe states. By the safety criterion, $w$ has label $i$ and
no strict $i$-move from $w$ is safe for $i$. This proves the first
assertion.

For the second, suppose that $v$ is maximal among the states unsafe
for both colors. Obtain an $i$-witness $w^i$ for each $i$ by the
first assertion. For suitable $a\supseteq v_0$ and $b\supseteq v_1$
we have
\[
         w^0=(v_0,b),\qquad w^1=(a,v_1).
\]
Their labels differ, so at least one inclusion is strict. Now $(a,b)$
is reachable from $w^0$ by a $0$-move and from $w^1$ by a $1$-move.
It is therefore unsafe for both colors and strictly larger than $v$,
a contradiction.
\end{proof}

In particular, once we have an $i$-witness, any $i$-move can be
answered by an $\opp i$-move to another $i$-witness. This is how we
will keep a number in states labeled $i$ on side~$i$.

\begin{example}
With one coordinate of each color, write the two bits in color order.
Label $01$ and $11$ by $0$, leaving $00$ and $10$ neutral. The state
$11$ admits no strict $0$-move. The only strict $0$-move from $01$
leads to $11$. Thus $01$ is a $0$-witness. Even the neutral state
$00$ is $0$-unsafe, since color $1$ can move from $00$ to $01$.
\end{example}

\begin{lemma}[Projection]\label{lem:project}
Suppose a longer list inherits every nonneutral label on the shorter
list, in the sense that all extensions of a state labeled $i$ have
label $i$. The projection of an $i$-safe state is $i$-safe.
\end{lemma}

\begin{proof}
Project the collection of all $i$-safe states. An opposing move
lifts to the longer list by leaving the remaining coordinates alone.
If a projection has label $i$, choose a safe lift and take strict
safe $i$-moves until its projection changes. As long as the projection
is unchanged the obligation persists, and only finitely many extra
bits can be added. The composite projects to a strict $i$-move
within the projected collection. This collection is closed for $i$.
\end{proof}

\subsection{The tree}\label{sub:tree}
The root $\lambda$ has the empty list and its unique state is
neutral. Each regular node $\beta$ has children
$\alpha_j=\child{\beta}{(g,j)}$ in lexicographic order of
$(g,j)\in\omega^2$. We call $g$ the \emph{group} and $j$ the
\emph{copy} within it. Copies in one group make the same guesses
but have separate enumeration procedures. The parent depth
$|\beta|$ determines the operation, with $e$ starting at zero.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Parent depth & Side $d$ & Operation at the child\\
\midrule
$4e$   & $0$ & Add a coordinate of color $0$ for $W_e$\\
$4e+1$ & $1$ & Add a coordinate of color $1$ for $W_e$\\
$4e+2$ & $0$ & Test for a realization above $e$ on side $0$\\
$4e+3$ & $1$ & Test for a realization above $e$ on side $1$\\
\bottomrule
\end{tabular}
\end{center}
An addition creates one c.e. set on each side. A node's list
consists of the coordinates added along its path. Tests count toward
depth but add no coordinates. On side $i$, bits of color $i$ are
\emph{external}. Setting such a bit requires membership in its
designated $W_e$, called its raw set. Bits of color $\opp i$ are
\emph{internal} and may be set freely.

List all Boolean vectors on the states at $\beta$, including
nonneutral states, in a fixed computable order. Let $Y_{\beta,g}$
be row $g$ modulo the table size. Every vector occurs for arbitrarily
large $g$. The entries predict answers to the questions in
Section~\ref{sub:questions}.

Every nonneutral label is inherited. At each neutral parent state
$u$ use the following rules.
\begin{itemize}
\item \emph{Addition.} Leave $(u,0)$ neutral. Leave $(u,1)$ neutral
if $Y_{\beta,g}(u)=\yes$, and label it $d$ otherwise. The prediction
concerns opportunities at $u$ with $x\in W_e$ on side $d$.
Request precisely the neutral states of the extended list.
\item \emph{Test.} Leave $u$ neutral if $Y_{\beta,g}(u)=\yes$, and
label it $d$ otherwise. The prediction concerns a final realization
of $u$ above $e$ on side $d$. Request all the states that were neutral
at the parent, including those just labeled.
\end{itemize}
A request for $v$ means that we seek opportunities to place numbers
in state $v$ on \emph{each} side. Every request projects to a neutral
parent state. At an addition a request with a positive new bit
requires a positive prediction. At a test a negative prediction must
itself be checked for safety, since a number may already have the
state that has just acquired a label.

The root is regular. A child of a regular node is \emph{regular}
if all its requested states are safe for both colors. Otherwise it
is \emph{terminal} and has no children. This defines a computable
tree, with all its finite lists, labels and requests.

\begin{lemma}[Extension by zeros]\label{lem:extend}
An $i$-safe state extends by zeros to an $i$-safe state at every
regular child.
\end{lemma}

\begin{proof}
For an added bit of color $i$, take all $i$-safe parent states with
the bit set to zero. This collection is closed for $i$. For an added
bit of color $\opp i$, take both extensions of each $i$-safe parent
state. Any new obligation is for $\opp i$, and an old safe response
of color $i$ can be made with the extra bit unchanged.

At a test, each old neutral state is requested, so regularity makes
it safe for both colors. For the remaining states argue by downward
induction in the finite partial order. Their labels are unchanged.
All strict opposing moves and any strict safe response required by
the old label have larger targets, for which the induction has
already established preservation of safety. Apply the safety
criterion.
\end{proof}

\section{Observations and bounds on action}\label{sec:observations}

The definitions in this section describe computations on a history of
the construction. Section~\ref{sec:construction} gives the rule that
extends a history by one stage. We will check that every query used
by the rule is answered by the history already in hand.

\subsection{Positions and sets}
Write $\beta\preceq\alpha$ if $\beta$ is a prefix of $\alpha$,
and let $C(\beta)$ be its cone of extensions, including $\beta$.
For incomparable nodes we use left and right in the lexicographic
order at the first disagreement. Let $L(\alpha)$ be the set of nodes
strictly to the left of $\alpha$. No prefix of $\alpha$ belongs to
$L(\alpha)$.

Snapshot $s$ records, for each side $i$ and each number $x$, a
position $\pi_{i,s}(x)$ in the tree and a state $v_{i,s}(x)$ on the
list there. Initially all positions are the root with its empty state.
The actions of stage $s$ produce snapshot $s+1$. We impose the
following conventions throughout.
\begin{enumerate}
\item A position has depth at most $x$. A change of position goes
either to a proper extension or strictly to the left.
\item Each transition preserves all positive bits on the common
prefix of the old and new positions.
\item In snapshot $s$, each positive external bit is backed by
$x\in W_{e,s}$ for its raw set.
\end{enumerate}

If $\gamma$ is a node that adds a coordinate, its set $S^i_\gamma$
on side $i$ consists of the $x$ for which, in some snapshot, the
position lies in $C(\gamma)$ and the bit belonging to $\gamma$ is
positive. Record membership permanently, including for numbers that
later leave the cone. At any node $\alpha$ write
\[
       \sigma_{i,s}(\alpha,x),\qquad \sigma_i(\alpha,x)
\]
for the patterns given by these sets along the path to $\alpha$,
using respectively the entries through snapshot $s$ and the entries
over all time. Both are defined even for numbers that never visit
$C(\alpha)$. The first tends to the second, since its list is finite
and each positive entry is permanent.

Once a number leaves $C(\gamma)$ it is to the left of $\gamma$
forever. Consequently, if $\alpha\preceq\pi_{i,s}(x)$, the pattern
$\sigma_{i,s}(\alpha,x)$ is exactly the projection of the current
state. Indeed, any earlier entry on this prefix has been preserved
ever since it was made. The use of the actual sets in $\sigma$
matters particularly when $\alpha$ is off the current path.

\subsection{Availability}
A number $x$ is \emph{real} on side $i$ if $x\in D_i$. At stage
$s$ we use the live domains
\[
             D_{0,s}=\omega\setminus A_s,\qquad D_{1,s}=\omega.
\]
A live number $x$ is \emph{active} if $x\le s$. An observation of
an active $x$ at stage $r$ is \emph{correct relative to $B$} if
\begin{equation}\label{eq:correct}
                A_r\rest(x+1)= B\rest(x+1).
\end{equation}
Call the observation \emph{good} if it is correct relative to $A$. At a good observation of $x$, every live
$y\le x$ on that side is real. Each fixed real number is active and
satisfies~\eqref{eq:correct} with $B=A$ at all sufficiently late stages.

\begin{definition}\label{def:available}
For an active $x$ on side $i$ at snapshot $s$, put
$\pi=\pi_{i,s}(x)$. A state $v$ at $\alpha$ is \emph{available}
for $x$ if
\begin{enumerate}
\item $|\alpha|\le x$ and $\pi\notin L(\alpha)$,
\item $v$ and $v_{i,s}(x)$ agree on the longest common prefix of
$\alpha$ and $\pi$, and
\item for each positive external bit of $v$ we have $x\in W_{e,s}$
for its raw set.
\end{enumerate}
An available observation is \emph{resident} if $\pi\in C(\alpha)$
and \emph{fresh} otherwise.
\end{definition}

In the fresh case $\pi$ is a proper prefix of $\alpha$ or lies
strictly to its right. No coordinate on the new suffix of $\alpha$
can have received $x$ previously. Otherwise $x$ would still be in
the cone of that coordinate or would lie to its left. Thus the
proposed state is compatible with all enumerations already made.
An external zero may be temporary, even if $x$ already belongs to
the raw set.

Availability is a question about a snapshot. It imposes no safety
test or bound on action. Many nodes may use the same observation,
and we can consult it long after $x$ has changed position. Fresh
observations provide opportunities for entry. Resident observations
will ensure that a negative prediction can be contradicted by final
memberships.

\subsection{Questions and guesses}\label{sub:questions}
Fix a regular parent $\beta$ with next operation $(d,e)$ as in
Section~\ref{sub:tree}. We define the question $Q_\beta(v)$ on
each state $v$ of its list.

\smallskip
\noindent\emph{Addition.}
Write $\Hit^B(\beta,v,k,u)$ if there are $k\le x\le r\le u$
such that at snapshot $r$ on side $d$ the state $v$ is available
at $\beta$ for $x$, we have $x\in W_{e,r}$, and the observation is
correct relative to $B$. Both kinds of availability count. Put
\begin{equation}\label{eq:add}
            Q_\beta(v)\ \Longleftrightarrow\
            \forall k\,\exists u\ \Hit^A(\beta,v,k,u).
\end{equation}
The conjunction with raw membership must hold at the observation
itself.

\smallskip
\noindent\emph{Test.}
Use the final sets of the parent and put
\begin{equation}\label{eq:test}
       Q_\beta(v)\ \Longleftrightarrow\
       \exists x\in D_d\ \bigl[x>e\ \land\ \sigma_d(\beta,x)=v\bigr].
\end{equation}
This asks for just one realization above a specified bound. We will
repeat tests at arbitrarily large bounds.

\smallskip
Using a history through snapshot $t$, form the Boolean value
\begin{equation}\label{eq:scan}
\Scan(\beta,v,k,t)=
\begin{cases}
 \Hit^{A_t}(\beta,v,k,p_t(k)) & \text{at an addition},\\
 \exists x\in D_{d,t}\ [e<x\le k\ \land\
     \sigma_{d,t}(\beta,x)=v] & \text{at a test}.
\end{cases}
\end{equation}
In particular a later approximation $A_t$ is used to reconsider
observations made at earlier snapshots.

\begin{lemma}\label{lem:scan}
For a computable history as above,
$\displaystyle\lim_k\lim_t\Scan(\beta,v,k,t)=Q_\beta(v)$.
Both limits exist.
\end{lemma}
\begin{proof}
At an addition, for fixed $k$, the bound $p_t(k)$ settles to $p(k)$
and $A_t$ eventually agrees with $A$ through $p(k)$. The inner
limit is $\Hit^A(\beta,v,k,p(k))$. The bounded search in $\Hit^B$
is uniformly decidable with oracle $B$. The history is fixed and
computable, and the only oracle comparisons are~\eqref{eq:correct}.
If~\eqref{eq:add} holds, Lemma~\ref{lem:dom} and monotonicity in
$u$ make the inner limit true for almost all $k$. Otherwise some
threshold $k_0$ has no witness at any time, and the same holds for
every $k\ge k_0$.

At a test only finitely many $x$ occur for fixed $k$. Liveness and
the patterns on those $x$ settle to their final values. The outer
limit therefore gives~\eqref{eq:test}.
\end{proof}

For fixed $\beta$ say that $g$ \emph{matches at $(r,t)$} if
\[
          Y_{\beta,g}(v)=\Scan(\beta,v,g+r,t)
          \qquad\text{for every state }v .
\]
Define
\begin{equation}\label{eq:through}
 \Through(\beta,g,n,s)\ \Longleftrightarrow\
  (\forall r<n)(\exists t\in[n,s])\
       [g\text{ matches at }(r,t)] .
\end{equation}
A group is \emph{successful} at $\beta$ if
$\forall n\,\exists s\ \Through(\beta,g,n,s)$. It is \emph{accurate}
if $Y_{\beta,g}=Q_\beta$. In~\eqref{eq:through} different $r$ may
use different $t$. The condition persists when $s$ increases or
$n$ decreases.

\begin{lemma}\label{lem:successful}
For a computable history, at each regular parent there is a
successful group and every successful group is accurate.
\end{lemma}
\begin{proof}
By finiteness and repetition of the table, choose $g$ carrying
the true vector beyond all thresholds for the outer limit in
Lemma~\ref{lem:scan}. For each $n$, all $r<n$ then match at all
sufficiently late times. Conversely, success gives arbitrarily late
matches for each $r$ by taking $n>r$ arbitrarily large. Hence the
inner limit at $g+r$ equals the guessed vector. Let $r$ tend to infinity.
\end{proof}

\subsection{Certificates and copies}\label{sub:cert}
Fix a group $g$ and write $\alpha_j=\child{\beta}{(g,j)}$.
Let $\Probe^B(\alpha_j,k,u)$ mean that for every requested state
at $\alpha_j$ and each side there is a fresh observation of that
state there, correct relative to $B$, with $k\le x\le r\le u$
at snapshot $r$. The witnesses $x,r$ may depend on the request and
the side. Like $\Hit^B$, this is a bounded search, monotone in $u$.

Say that $n$ is \emph{certified} at $\alpha_j$ by stage $z$ if at
some single stage $s$ with $n\le s\le z$ we have
\begin{equation}\label{eq:cert}
  \Through(\beta,g,n,s)
  \quad\land\quad
  (\forall k\in[j,n))\ \Probe^{A_s}(\alpha_j,k,p_s(k)).
\end{equation}
The interval $[j,n)$ is empty if $n\le j$. All the probes in
\eqref{eq:cert} use the same approximation $A_s$. Define the
\emph{action bound} recursively by
\begin{align}
 h_\lambda(z)&=z,\notag\\
 h_{\alpha_j}(z)&=\min\bigl\{h_\beta(z),\
      \max\{n:n\text{ is certified at }\alpha_j\text{ by }z\}\bigr\}.
      \label{eq:cap}
\end{align}
Zero is always certified. The bound is nondecreasing in $z$, is at
most $z$, and cannot increase on passage to a descendant. Call a
node \emph{large} if its action bound is unbounded.

\begin{lemma}\label{lem:cap}
For a computable history the following hold.
\begin{enumerate}
\item\label{it:failed} If $g$ is unsuccessful, there is a $B$ such that
$h_\gamma(s)\le B$ for all $s$ and all $\gamma\in\bigcup_j C(\alpha_j)$.
\item\label{it:fresh} If $\alpha_j$ is large, then each of its
requests has good fresh observations on each side for arbitrarily
large numbers.
\item\label{it:simul} Suppose $\beta$ is large and $g$ is successful.
If
\begin{equation}\label{eq:simul}
       (\forall k)(\forall j\le k)(\exists u)\
                     \Probe^A(\alpha_j,k,u),
\end{equation}
then some $\alpha_j$ is large.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{it:failed} choose $n$ for which~\eqref{eq:through} fails
at every $s$. No copy can certify any $m\ge n$, by downward closure
in~$n$. The bound passes to every descendant.

For~\ref{it:fresh} fix $k\ge j$. The probe in~\eqref{eq:cert} for
this $k$ eventually agrees with $\Probe^A(\alpha_j,k,p(k))$,
since the oracle comparisons concern numbers at most $p(k)$ once
the bound has settled. Largeness gives certificates for arbitrarily
large $n>k$, witnessed at stages $s\ge n$. Thus the limiting probe
is true. We can take $k$ as large as desired.

For~\ref{it:simul} consider a \emph{single} oracle predicate
\[
           R^B(k,u)\ \Longleftrightarrow\
           (\forall j\le k)\ \Probe^B(\alpha_j,k,u).
\]
By~\eqref{eq:simul} and monotonicity in $u$, the maximum of finitely
many witnesses suffices on each input $k$ at $B=A$.
Lemma~\ref{lem:dom} gives $K$ such that $R^A(k,p(k))$ holds for
every $k\ge K$. Fix a copy $j\ge K$. For each $n$, the finitely
many tests $j\le k<n$ in~\eqref{eq:cert} all pass at every
sufficiently late stage. The first conjunct also holds eventually
by success. Thus $n$ is certified, and $h_\beta$ eventually reaches
$n$. It follows that $h_{\alpha_j}$ is unbounded.
\end{proof}

Applying domination separately
to each copy would give thresholds $K_j$ with no reason for any
$j$ to satisfy $j\ge K_j$. The simultaneous search gives a common
threshold before the copy is chosen. Copy $j$ ignores exactly the
tests below $j$.

\section{The construction}\label{sec:construction}

The role of the action bound depends on the destination. An ordinary
move to $\alpha$ must satisfy $x\le h_\alpha(s)$. At a terminal
node, waiting for this inequality could lose a fresh opportunity.
We therefore bound the cost of the node and check the history of
smaller numbers instead.

\subsection{The stage rule}
The cost $c(\alpha)$ is the sum of $g+j+1$ over the entries $(g,j)$
of $\alpha$. At stage $s$ consider as destinations only nodes of
cost at most $s$ and depth at most $x$. Act independently for each
active $x$ on each side $i$, always reading the same history through
snapshot $s$. Inactive numbers retain their positions and states.
Use fixed effective orders for all choices left unspecified below.

\smallskip
\noindent\emph{Urgent moves.}
A terminal node $\tau$ is urgent for $x$ on side $i$ at stage $s$
if the following three conditions hold.
\begin{enumerate}
\item Some request at $\tau$ is $i$-unsafe and has a fresh
observation for $x$ on side $i$ at snapshot $s$.
\item $c(\tau)\le h_\tau(s)$.
\item There is no $y$ satisfying
\begin{equation}\label{eq:block}
   h_\tau(s)\le y<x,\qquad y\in D_{i,s},\qquad
               (\exists t\le s)\ \pi_{i,t}(y)=\tau .
\end{equation}
\end{enumerate}
If there is an urgent node, choose the leftmost one. Distinct
terminal nodes are incomparable. Freshness ensures that this
destination properly extends the current position or is to its left.
The visit in~\eqref{eq:block} counts even if $y$ has since moved
away. There is no upper bound on $x$ in terms of $h_\tau(s)$.

\smallskip
\noindent\emph{Ordinary moves.}
If no terminal is urgent, look for a regular node $\alpha$ among
the candidate destinations satisfying $x\le h_\alpha(s)$ and
such that either $\alpha$ properly extends $\pi_{i,s}(x)$ or
$\alpha$ lies strictly to its left. Choose any such node if one exists. Otherwise keep the current
position.

\smallskip
\noindent\emph{Updating the state.}
At the resulting position choose a state satisfying all of the
following requirements, even when the position has not changed.
\begin{enumerate}
\item Preserve all old positives on the common prefix of the old
and new positions.
\item Set the external bits exactly according to membership in the
corresponding $W_{e,s}$.
\item The state is $\opp i$-safe and does not have label $\opp i$.
\item At a terminal node the state is an $i$-witness.
\end{enumerate}
Record the new positions and states as snapshot $s+1$, and enumerate
the entries specified by that snapshot. Only the resulting state is
used for enumeration. In particular, all active inputs are updated
using stage-$s$ raw memberships, and no admission made in this update
can block another admission at the same stage.

\begin{lemma}\label{lem:act}
The required state always exists. In every snapshot the conventions
of Section~\ref{sec:observations} hold, and on side $i$ each state
is $\opp i$-safe, is not labeled $\opp i$, and is an $i$-witness if
its position is terminal.
\end{lemma}

\begin{proof}
Induct on snapshots, beginning at the neutral root. Suppose first
that the new position is regular. Project the old state to the
longest common prefix. It is $\opp i$-safe by
Lemma~\ref{lem:project}. Extend it by zeros along the remaining
path, applying Lemma~\ref{lem:extend} at each step. Add every
missing positive external bit required at this stage. The old
external positives were backed, and this $i$-move preserves
$\opp i$-safety. A final internal move reaches an $\opp i$-safe
state whose label is different from $\opp i$, by the observation
following Definition~\ref{def:safe}.

If we enter a new terminal, take an $i$-unsafe fresh request
witnessing urgency. It agrees on the common prefix and its external
positives are backed. Lemma~\ref{lem:colors} gives an internal
move to an $i$-witness. If we remain at a terminal, we already
have such a witness by induction. In either case add all required
external bits. By the definition of a witness the resulting state
is still $i$-unsafe. A further internal move reaches an $i$-witness,
which is $\opp i$-safe by Lemma~\ref{lem:colors} and has label $i$.

All chosen states satisfy the requirements. Backing persists at
snapshot $s+1$ by monotonicity of the raw sets. Inactive inputs
preserve the inductive assertions for the same reason.
\end{proof}

\subsection{Effectiveness of the history}\label{sub:effective}
We can list all nodes of cost at most $s$ by a finite search,
since their lengths and all entries are bounded by $s$. All the finite
games, the requests and the tests of regularity are computable.
The preceding proof justifies a finite search through the states
for the update.

For clarity, consider the dependence of an action at stage $s$ on
earlier snapshots. To evaluate~\eqref{eq:cap} one searches for
certificates at times $t\le s$. The probes at $t$ use snapshots
through $p_t(k)\le t$. A match required at some $r\le t$ uses
a scan through snapshot $r$, since $p_r(k)\le r$. A test can ask
for the history of a number greater than the snapshot time. Such
a number has never been active and is still at the root. In all
these computations the set in the right side of~\eqref{eq:correct}
is the indicated finite-stage approximation. Condition~\eqref{eq:block}
also uses only the history through $s$.

Thus we can compute snapshot $s+1$ from the finite history through
$s$. The sets $S^i_\gamma$ are uniformly c.e. in their finite
parameters $i,\gamma$, with no oracle. This establishes the
computability hypothesis used in Lemmas~\ref{lem:scan}--\ref{lem:cap}.
In particular, when applying Lemma~\ref{lem:dom} to a search with
oracle $B$, we compute the same history for all $B$. The oracle
enters only in the comparison~\eqref{eq:correct}. The stage
algorithm never asks for an index for its own history or for the
limit $p$.

\subsection{Final positions}
We say that $x$ on side $i$ \emph{ends in} a region of the tree
if its position is eventually constant there.

\begin{lemma}\label{lem:stop}
Each real $x$ has a final position and state. At every prefix
$\alpha$ of the final position, the pattern $\sigma_i(\alpha,x)$
equals the projected final state, and its external bits agree with
the corresponding raw memberships. At every sufficiently late
snapshot this pattern gives a good resident observation at $\alpha$.
\end{lemma}
\begin{proof}
Once a first entry of the position is chosen, it can only decrease
in the lexicographic well-order of $\omega^2$. A move to a proper
prefix is forbidden. After the first entry settles, the same
argument applies to the second entry if one is ever chosen.
Continuing for at most $x$ entries gives stabilization. The finitely
many bits on the final path can thereafter change only from zero
to one.

The identity between the projected state and the actual pattern
follows from preservation of positives and the impossibility of
return to a cone after leaving it. A real number is active at all
sufficiently late stages. Its external bits are then updated at
each stage to agree with the raw sets at that stage. Taking limits
gives the assertion about external bits. Finally $A_s$ is eventually
correct through $x$, which proves goodness as well as availability.
\end{proof}

\section{Visits and selection of a branch}\label{sec:branch}

A \emph{visitor} to a region on side $i$ is a real number whose
position belongs to that region at some snapshot. A visitor is
counted even if it later leaves. Finiteness of visitors to the left
of a chosen node will be an inductive hypothesis. The next three
lemmas explain the different roles of the two types of move.

\begin{lemma}[Bounded action]\label{lem:limited}
Let $R$ be a region not containing the root. If $h_\alpha(s)\le B$
for every $\alpha\in R$ and every $s$, then $R$ has only finitely
many visitors on each side.
\end{lemma}
\begin{proof}
Fix a side and consider the first entry of each visitor. Ordinary
entry requires $x\le B$. Urgent entry requires a terminal $\tau$
of cost at most $B$, so only finitely many such terminals need be
considered.

Fix one of them. If there is no real admission $y\ge B$ there,
all real admissions are below $B$. Otherwise take one such $y$
and let $r$ be a stage admitting it. Through stage $r$ only finitely
many numbers have been active. At each later stage $s$, this $y$
is live, has a recorded visit, and satisfies $h_\tau(s)\le B\le y$.
It therefore blocks every larger admission by~\eqref{eq:block},
even after leaving $\tau$. This leaves only finitely many possible
real admissions.
\end{proof}

In particular, if $\alpha$ is not large, its entire cone has only
finitely many visitors on each side. For an unsuccessful group the
same conclusion holds for the union of the cones of all its copies,
by Lemma~\ref{lem:cap}\ref{it:failed}. A separate bound for each
copy would not suffice for this conclusion.

\begin{lemma}[A large terminal]\label{lem:trap}
Let $\tau$ be a large terminal. Suppose that $L(\tau)$ has only
finitely many visitors on side $i$ and that some request at $\tau$
is $i$-unsafe. Infinitely many real numbers on side $i$ end at
$\tau$.
\end{lemma}
\begin{proof}
Suppose first that $\tau$ has only finitely many visitors on this
side. Eventually $h_\tau(s)$ exceeds $c(\tau)$ and all those
visitors. By Lemma~\ref{lem:cap}\ref{it:fresh} there are good fresh
observations of the unsafe request for arbitrarily large $x$,
hence at arbitrarily late stages $s$. At such a stage every smaller
live number is real. A blocker in~\eqref{eq:block} would therefore
be a visitor to $\tau$ at least as large as $h_\tau(s)$, which is
impossible. Hence $\tau$ is urgent. The action sends $x$ to $\tau$
or to a terminal in $L(\tau)$. Both regions together have only
finitely many visitors by supposition, contradicting the unbounded
choice of real $x$.

Thus infinitely many real numbers visit $\tau$. It has no children,
so every departure is to $L(\tau)$, accounting for only finitely
many of them.
\end{proof}

This is the reason for the strict upper bound $y<x$ in
\eqref{eq:block}. At a good observation of $x$ we have no information
about the eventual fate of larger live numbers. In the opposite
direction, the proof of Lemma~\ref{lem:limited} needs a single
permanent visitor to block only numbers larger than itself.

\begin{lemma}[Coverage]\label{lem:cover}
If $\alpha$ is large and regular and $L(\alpha)$ has only finitely
many visitors on side $i$, then all but finitely many $x\in D_i$
end in $C(\alpha)$.
\end{lemma}
\begin{proof}
Discard the visitors to $L(\alpha)$ and the numbers below $|\alpha|$.
If a remaining number ended outside $C(\alpha)$, its final position
would be a proper prefix of $\alpha$ or strictly to its right.
At a sufficiently late stage $s$ we have $s\ge c(\alpha)$ and
$h_\alpha(s)\ge x$, so $\alpha$ is an ordinary destination.
Whether an urgent move takes precedence or an ordinary move is
made, the position must change, contrary to Lemma~\ref{lem:stop}.
\end{proof}

\subsection{The selection invariant}
Call the label $i$ \emph{external} on side $i$, and the label
$\opp i$ \emph{internal}. For a node $\alpha$ consider the property
\begin{equation}\label{eq:rare}
 \text{For each }i,\quad
 \bigl\{x\in D_i:x\text{ ends in }C(\alpha)
  \ \land\ \sigma_i(\alpha,x)\text{ has label }i\bigr\}
  \text{ is finite.}
\end{equation}
We call this property \emph{rarity}. A node is \emph{selected} if
it is regular, is large, has only finitely many visitors to its left
on either side, and satisfies rarity. The root is selected.
The restriction to numbers ending in the cone in~\eqref{eq:rare}
lets us prove rarity for a child before knowing that it is regular.

For a selected $\beta$, let $g$ be the least successful group at
$\beta$, which exists by Lemma~\ref{lem:successful}. Again write
$\alpha_j=\child{\beta}{(g,j)}$.

\begin{lemma}[Existence of a large copy]\label{lem:copy}
Some $\alpha_j$ is large. For the least such $j$, the region
$L(\alpha_j)$ has only finitely many visitors on either side.
\end{lemma}
\begin{proof}
Every neutral state at $\beta$ has good available observations on
both sides for arbitrarily large numbers. At the root this follows
from the infinitude of both domains and eventual correctness through
each fixed number. Elsewhere a neutral state is requested, so
Lemma~\ref{lem:cap}\ref{it:fresh} gives even fresh observations.

Suppose that no copy in group $g$ is large. Fix $j$. On either
side only finitely many real numbers ever visit the region
\begin{equation}\label{eq:discard}
                       L(\alpha_j)\cup C(\alpha_j).
\end{equation}
Indeed, it consists of $L(\beta)$,
the cones of all children in groups $f<g$, and the cones of the
copies with numbers at most $j$ in group $g$. The first region is
handled by selection of $\beta$. Each of the finitely many earlier
groups is unsuccessful and has a common bound for all its copies.
The remaining finitely many cones are bounded by our supposition.
Apply Lemma~\ref{lem:limited} to these regions.

Fix a requested state $v$ at $\alpha_j$ and a side $i$. Its
projection $u$ at $\beta$ is neutral. We need good observations of
$u$ on this side with any additional backing required by $v$.
A test, a new zero, or a new internal positive requires no additional
backing. For a new external positive, $i=d$ and the request rule
gives $Y_{\beta,g}(u)=\yes$. Accuracy of $g$ gives~\eqref{eq:add}.
Thus in this case too there are good observations for arbitrarily
large $x$, now with $x\in W_{e,r}$ at the observation snapshot $r$.

Discard the visitors to~\eqref{eq:discard} and all $x<|\alpha_j|$.
The remaining observations are fresh for $v$ at $\alpha_j$
\emph{at the same snapshot}. The current position is outside the
child's cone and is not to its left. Its common prefix with the child
is a prefix of $\beta$, where the parent observation supplies
agreement. All positive external bits have the required backing.
These are exactly the conditions of Definition~\ref{def:available}.

For any $k$ choose such an observation with $x\ge k$ for each
request and each side. The maximum of their finitely many times
(or zero for no requests) witnesses $\Probe^A(\alpha_j,k,u')$
for some $u'$. Since $j$ was arbitrary, we obtain~\eqref{eq:simul}.
Lemma~\ref{lem:cap}\ref{it:simul} now gives a large copy, a
contradiction.

For the least large copy, repeat the finite-visitor argument with
$C(\alpha_j)$ omitted from~\eqref{eq:discard}. All earlier copies
in its group are bounded, which proves the assertion about its left
region.
\end{proof}

The hypothesis that no copy is large served only to prove totality
of the simultaneous search. We have made no assumption that the
copy we eventually select preserves the opportunities it uses.

\begin{lemma}[Rarity at an accurate child]\label{lem:rare}
If $\beta$ satisfies rarity and $g$ is accurate, then every child
$\alpha_j$ in that group satisfies rarity, including any terminal
child.
\end{lemma}
\begin{proof}
Fix a side $i$ and consider $x\in D_i$ ending in $C(\alpha_j)$
whose pattern there is labeled $i$. If the label was inherited,
then $x$ is already among the finitely many exceptions at $\beta$.
Otherwise the operation was for $d=i$, the parent pattern
$u=\sigma_i(\beta,x)$ was neutral, and $Y_{\beta,g}(u)=\no$.
Fix this $u$. There are only finitely many choices.

At a test, failure of~\eqref{eq:test} implies $x\le e$. At an
addition the new bit is positive and external. By
Lemma~\ref{lem:stop}, $x\in W_e$, and at all sufficiently late
snapshots $r$ the state $u$ gives a good resident observation at
$\beta$ with $x\in W_{e,r}$. Since~\eqref{eq:add} is false, there
is a $k$ for which no such observation with $x\ge k$ exists.
Hence $x<k$. This proves finiteness in both cases.
\end{proof}

\begin{proposition}[Extension of the branch]\label{prop:advance}
At any selected node, the least large copy in the least successful
group is selected. At every selected node $\alpha$, on either
side $i$, all but finitely many $x\in D_i$ have neutral pattern
$\sigma_i(\alpha,x)$.
\end{proposition}
\begin{proof}
The indicated child is large and has only finitely many visitors
to its left on each side by Lemma~\ref{lem:copy}. Its group is
accurate, so it satisfies rarity by Lemma~\ref{lem:rare}. If it
were terminal, some request would be unsafe for a color $i$.
Lemma~\ref{lem:trap} would put infinitely many real numbers of
side $i$ there permanently. By Lemmas~\ref{lem:act} and~\ref{lem:stop}
their final patterns would all be $i$-witnesses and hence labeled
$i$. This contradicts rarity. The child is regular and therefore
selected.

Now let $\alpha$ be selected. By Lemma~\ref{lem:cover} all but
finitely many real numbers on side $i$ end in $C(\alpha)$.
Rarity disposes of the external label. An internal label would
persist along the rest of the final path, contradicting the state
invariant in Lemma~\ref{lem:act}. This leaves only neutral patterns
apart from finitely many exceptions.
\end{proof}

Starting with $\beta_0=\lambda$, let $\beta_{n+1}$ be the child
of $\beta_n$ specified by Proposition~\ref{prop:advance}.
This gives a branch with $|\beta_n|=n$. For every fixed $n$
cofinitely many real numbers end in $C(\beta_n)$ on either side.
The finite exceptional set depends on $n$, as it must since the
depth of a number $x$ never exceeds $x$.

\section{Transfer of patterns and the index maps}\label{sec:iso}

We now use the test levels. Their purpose is to turn eventual
neutrality, a statement about one side at a time, into a comparison
of the two sides.

\begin{lemma}[Transfer]\label{lem:transfer}
Fix a node $\alpha$ of the branch and a collection $\mathcal P$
of states on its list. If $\sigma_i(\alpha,x)\in\mathcal P$ for
infinitely many $x\in D_i$, then for each $d\in\{0,1\}$ there are
infinitely many $y\in D_d$ with $\sigma_d(\alpha,y)\in\mathcal P$.
\end{lemma}
\begin{proof}
Fix $d$ and a bound $k$. Choose a later test on side $d$ with
parameter $e\ge k$, from $\beta$ to $\gamma$ on the branch.
By Proposition~\ref{prop:advance} we can choose one of the given
$x$ on side $i$ whose pattern at $\gamma$ is neutral. The test
added no coordinate, so $u=\sigma_i(\beta,x)$ was neutral at
$\beta$ and the chosen group answered yes at $u$. Indeed, an
inherited label would persist, and a negative answer would give
label $d$ at $\gamma$.

The group is accurate. By~\eqref{eq:test} there is $y\in D_d$
above $e$ with $\sigma_d(\beta,y)=u$. Projection to $\alpha$
gives $\sigma_d(\alpha,y)=\sigma_i(\alpha,x)\in\mathcal P$.
Since $y>k$ and $k$ was arbitrary, this proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Read the pairs of sets on the branch in order of addition, omitting
the tests. Explicitly, for $d\in\{0,1\}$ take
\begin{equation}\label{eq:lists}
  (U_{2e+d},V_{2e+d})
      =\bigl(S^0_{\beta_{4e+d+1}},S^1_{\beta_{4e+d+1}}\bigr).
\end{equation}
The coordinate $2e+d$ is external on side $d$. By
Lemma~\ref{lem:cover}, all but finitely many real numbers on that
side end in the cone of $\beta_{4e+d+1}$. By Lemma~\ref{lem:stop}
their membership in the coordinate agrees with their membership
in $W_e$. This proves~\eqref{eq:exhaust}.

For any finite initial segment of the lists take a branch node
whose list contains it. Apply Lemma~\ref{lem:transfer} to all
states projecting to a given pattern on the initial segment, first
in one direction and then in the other. This gives~\eqref{eq:patterns}.
By Lemma~\ref{lem:criterion} the map
$J([A\cup U_m])=[V_m]$ is a lattice isomorphism.

It remains to bound the index maps. Success of a group and largeness
of a node are respectively the conditions
\[
   \forall n\,\exists s\ \Through(\beta,g,n,s),
   \qquad
   \forall n\,\exists s\ [h_\alpha(s)\ge n].
\]
Both are uniformly $\Pi^0_2$ by Section~\ref{sub:effective}.
Using $\D''$, we can test whether a given finite string chooses
at each step the least successful group and then the least large
copy in that group. This involves only finitely many comparisons
with smaller group numbers and smaller copy numbers within the
chosen group. Proposition~\ref{prop:advance} gives exactly one
passing string of every length, so a search in order of increasing
cost computes $\beta_n$ from $n$ in $\D''$.

The sets attached to a given node are uniformly c.e. Once the
oracle has selected $\beta_{4e+1}$ or $\beta_{4e+2}$, we obtain
ordinary c.e. indices for
\[
         W_{F(e)}=S^1_{\beta_{4e+1}},\qquad
         W_{G(e)}=A\cup S^0_{\beta_{4e+2}}.
\]
These choices give exactly~\eqref{eq:main}. The stage enumeration
uses the fixed data for $A$ and the array of Lemma~\ref{lem:dom}.
The use of $\D''$ in producing the indices is confined to selecting
the finite nodes.
\end{proof}

\section{Consequences}\label{sec:consequences}

The matching of patterns gives an isomorphism even before passing
to the quotient. We then consider the role of the degree of $A$,
first in determining $\LL^*(A)$ and then in realizing the same
lattice in other degrees. Finally, we use the bound on the index
maps to obtain representatives of prescribed orbits above $A$.

\subsection{Before passing to the quotient}
Cholak and Epstein~\cite[end of \S1]{CE} also pose the question
in terms of $\LL(A)$ and $\E$. The usual back-and-forth argument
can be applied directly to the paired lists. We include it to
distinguish the complexity of a bijection on points from that of
maps on indices.

\begin{corollary}\label{cor:lift}
Under the hypotheses of Theorem~\ref{thm:main} there is a bijection
$q\colon\omega\setminus A\to\omega$, with graph computable in
$\D''$, such that
\[
                B\longmapsto q[B\setminus A]
\]
is a lattice isomorphism from $\LL(A)$ onto $\E$ inducing on the quotients
the isomorphism $J$ constructed in Section~\ref{sec:iso}.
\end{corollary}

\begin{proof}
Build a matching of $D_0$ with $D_1$. At step $s$ take the least
unmatched point on side $s\bmod 2$. Choose the largest $n\le s$
for which some unmatched point on the other side agrees with it
on the first $n$ coordinates of~\eqref{eq:lists}. Match to the least
such point. The choice $n=0$ is always possible. Alternation ensures
that every point is matched.

This procedure is computable in $\D''$. First obtain the finitely
many indices for the relevant coordinates using $\D''$. With these
indices fixed, membership in any specified pattern and in the
appropriate domain is decidable in $\D'$. The existence of a
partner outside a given finite set is therefore decidable in $\D''$.
To decide the graph, test the domain and then run the matching until
the point is matched.

Fix $n$. By~\eqref{eq:patterns}, a length-$n$ pattern occurring
only finitely often on one side occurs only finitely often on both.
There are altogether only finitely many points in such patterns.
After they have been matched and $s\ge n$, each point chosen has
infinitely many possible partners agreeing through length $n$, of
which only finitely many have been used. Thus all but finitely many
pairs agree through length $n$. In particular,
\[
                   q[U_m\cap D_0]\eqstar V_m
                   \qquad\text{for each }m .
\]
If $B\in\LL(A)$, then $B\setminus A$ agrees modulo a finite set
with an even trace by~\eqref{eq:exhaust}. Its image is a finite
variant of a c.e. set and hence c.e. Conversely, for any c.e. $W$,
the odd coordinates show that $A\cup q^{-1}[W]$ is a finite variant
of a c.e. set. The assignments are exact inverses and preserve inclusion.
By the displayed equivalence they induce $J$ on classes.
\end{proof}

The argument uses closure under finite changes separately for each
set. It makes no claim about finding indices for the exact images
with the bound in Theorem~\ref{thm:main}.

\subsection{The degree hypothesis and the index bound}
\begin{corollary}\label{cor:degree}
A c.e. degree $\mathbf a$ is low$_2$ if and only if
$\LL^*(A)\cong\E^*$ for every coinfinite c.e. set $A$ of degree
$\mathbf a$.
\end{corollary}
\begin{proof}
The forward direction is Theorem~\ref{thm:main}. By
Shoenfield~\cite{Shoenfield}, every nonlow$_2$ c.e. degree contains
a c.e. set $A$ with no maximal superset. Such an $A$ is coinfinite
since its degree is nonzero. A coatom of $\LL^*(A)$ would be
represented by a maximal superset of $A$, whereas $\E^*$ has
coatoms by the existence of maximal sets~\cite{Friedberg}.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:sharp}
In every c.e. degree that is low$_2$ but not low there is a coinfinite c.e. set
$A$ for which no isomorphism $\LL^*(A)\to\E^*$ has a forward
index map computable in $\D'$.
\end{corollary}
\begin{proof}
By Downey, Jockusch and Schupp~\cite[\S4]{DJS}, choose $A$ in
the degree with $\overline A$ not semilow$_{1.5}$. An isomorphism
takes the least element $[A]$ to $[\D]$. Thus a forward index map
$F$ would satisfy
\[
              \{e:W_e\setminus A\text{ is finite}\}
                     =F^{-1}(\FIN),\qquad
              \FIN=\{b:W_b\text{ is finite}\}.
\]
Since $\FIN$ is c.e. in $\D'$, if $F\leT\D'$ the set on the left
would be $\Sigma^0_2$, a contradiction.
\end{proof}
\end{samepage}

Properly low$_2$ c.e. degrees exist (see, for example,
\cite{CE,Soare87}). Thus the arithmetical level of the index bound
cannot in general be lowered from $\Delta^0_3$ to $\Delta^0_2$.

\subsection{Realizing upper lattices in prescribed degrees}
Harrington's conjecture, as stated by Cholak, Downey and
Harrington~\cite[Conjecture~1.7]{CDH}, asks whether, given a
coinfinite c.e. set $A$ and a c.e. degree $\mathbf d$ with
$\deg_{\mathrm T}(A')\leq \mathbf d'$, there is a c.e. set
$B\in\mathbf d$ such that $\LL^*(A)\cong\LL^*(B)$. The statement
had earlier been announced as a theorem of Harrington by Cholak
and Harrington~\cite[Theorem~2.12]{CH}.

For low$_2$ sets $A$ we can omit the jump comparison altogether.
In fact, the same $B$ works for all such $A$. We write
$\cong_{\Delta^0_3}$ when both directions have index maps
computable in $\zeropp$, using $[C\cup W_e]$ as the element with
index $e$ in $\LL^*(C)$.

\begin{theorem}\label{thm:prescribed}
For every c.e. degree $\mathbf d$ there is a coinfinite c.e. set
$B\in\mathbf d$ such that, for every coinfinite low$_2$ c.e. set $A$,
\[
                  \LL^*(A)\cong_{\Delta^0_3}\LL^*(B).
\]
\end{theorem}

\begin{proof}
We construct $B$ with \emph{semilow complement}, that is, with
$\{e:W_e\setminus B\ne\D\}\leT\D'$. Fix a c.e. set $D\in\mathbf d$
and a computable enumeration of $D$ adding at most one number at
each stage. Partition $\omega$ into successive intervals $I_n$ of
size $n+1$. Start with $B_0=\D$. If $n$ enters $D$ at stage $s+1$,
put one number from $I_n$ into $B$. Choose the least one that is
not the least element of any nonempty $W_{e,s}\setminus B_s$
with $e<n$. At most $n$ choices are excluded. Make no other
enumerations into $B$.

Each interval receives at most one element of $B$, so $B$ is
coinfinite. Moreover, $n\in D$ exactly when $I_n\cap B\ne\D$.
Conversely, to decide membership in $B$ on $I_n$ using $D$, first
ask whether $n\in D$. If so, run the construction until the unique
choice in $I_n$ is made. Thus $B\eqT D$.

Fix $e$. Choose a stage after which no number at most $e$ enters
$D$. If $W_{e,s}\setminus B_s$ is nonempty at any later stage,
its least element survives the next step. The
successive least elements therefore form a nonincreasing sequence,
whose eventual value belongs to $W_e\setminus B$. Conversely, a
member of $W_e\setminus B$ witnesses nonemptiness at all sufficiently
late stages. Thus the computable tests for nonemptiness at stage $s$
converge to the desired answers. The limit lemma gives semilowness.

By Soare's effective isomorphism theorem~\cite{Soare82} there is an
effective isomorphism $K\colon\LL^*(B)\to\E^*$. For any $A$ as in
the statement, compose $J$ from Theorem~\ref{thm:main} with $K^{-1}$.
Both index maps for $K^{-1}\circ J$ are computable in $\zeropp$.
\end{proof}

\begin{corollary}\label{cor:everydegree}
A c.e. degree $\mathbf a$ is low$_2$ if and only if, for every
coinfinite c.e. set $A\in\mathbf a$ and every c.e. degree $\mathbf d$,
there is a coinfinite c.e. set $B\in\mathbf d$ with
$\LL^*(A)\cong\LL^*(B)$. The equivalence also holds with
$\cong_{\Delta^0_3}$ in place of $\cong$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:prescribed} gives the stronger forward implication.
For the converse it suffices to take $\mathbf d=\mathbf 0$.
A computable enumeration in increasing order of $\overline B$
identifies $\LL^*(B)$ with $\E^*$. Thus $\LL^*(A)\cong\E^*$ for
every such $A$, and Corollary~\ref{cor:degree} applies.
\end{proof}

\subsection{Hyperhypersimple orbits above a \texorpdfstring{low$_2$}{low2} set}
By Lachlan's characterization~\cite{LachlanLattice}, a coinfinite
c.e. set $H$ is hyperhypersimple if and only if $\LL^*(H)$ is a
Boolean algebra. Cholak, Downey and Greenberg~\cite[Theorem~1.3]{CDG}
showed that above any coinfinite low$_2$ c.e. set one can prescribe
the isomorphism type of this algebra, subject only to its having a
$\Sigma^0_3$ presentation. We can prescribe the orbit of $H$ itself.

Write $H\approx_{\Delta^0_3}K$ if there is an automorphism $\Phi$
of $\E$ with $\Phi(H)=K$ whose induced automorphism of $\E^*$ has
$\Delta^0_3$ index maps in both directions. The equality here is
exact. Maass's theorem~\cite[Theorem~2.2 and Remark~2.5]{Maass84}
(see also~\cite[Theorem~1.3]{CH}) gives, for hyperhypersimple $H,K$,
\[
     \LL^*(H)\cong_{\Delta^0_3}\LL^*(K)
       \quad\Longrightarrow\quad H\approx_{\Delta^0_3}K .
\]

\begin{theorem}\label{thm:orbit}
Let $A$ be a coinfinite low$_2$ c.e. set. For every hyperhypersimple
set $H$ there is a hyperhypersimple set $\widehat H\supseteq A$
such that $H\approx_{\Delta^0_3}\widehat H$.
\end{theorem}
\begin{proof}
Take $J,F,G$ as in Theorem~\ref{thm:main}. Write $H=W_h$ and put
$\widehat H=W_{G(h)}$. Then $A\subseteq\widehat H$ and
$J([\widehat H])=[H]$. Since $[H]$ is not the top element,
$\widehat H$ is coinfinite.

The interval above $[\widehat H]$ in $\LL^*(A)$ is $\LL^*(\widehat H)$.
Indeed, adjoining $\widehat H$ to any representative in this interval
changes it only finitely. The restriction of $J$ maps this interval
onto $\LL^*(H)$, with the same index maps, since
\[
\begin{aligned}
 J([\widehat H\cup W_e])
   &=J([\widehat H])\vee J([A\cup W_e])=[H\cup W_{F(e)}],\\
 J^{-1}([H\cup W_e])
   &=J^{-1}([H])\vee J^{-1}([W_e])=[\widehat H\cup W_{G(e)}].
\end{aligned}
\]
Thus the upper lattices are $\Delta^0_3$-isomorphic. In particular,
$\LL^*(\widehat H)$ is Boolean, so $\widehat H$ is hyperhypersimple.
Maass's theorem now gives the required automorphism.
\end{proof}

The abstract Boolean algebra does not determine the orbit.
Lerman, Shore and Soare~\cite{LSS} constructed two nonautomorphic
hyperhypersimple sets whose upper lattices modulo finite differences
are both isomorphic to the countable atomless Boolean algebra.
Only one of the two sets $H$ has a major subset that is $r$-maximal
in $H$. Theorem~\ref{thm:orbit} puts representatives of both orbits
above $A$. We can even move both sets there by the same automorphism.

\begin{theorem}\label{thm:simultaneous}
Let $A$ be a coinfinite low$_2$ c.e. set and let $H_0,\ldots,H_n$
be hyperhypersimple sets. There is a single $\Delta^0_3$-automorphism
$\Phi$ of $\E$ such that $A\subseteq\Phi(H_i)$ for all $i\le n$.
\end{theorem}
\begin{proof}
Put $K=\bigcap_{i\le n}H_i$, a coinfinite c.e. set. Given a c.e.
$X\supseteq K$, choose $Y_i\supseteq H_i$ c.e. with $[Y_i]$ a
complement of $[X\cup H_i]$ in $\LL^*(H_i)$. Then $X\cup Y_i\eqstar
\omega$, and intersecting $(X\cup H_i)\cap Y_i\eqstar H_i$ with $X$
gives $X\cap Y_i\eqstar X\cap H_i$. Thus $Y=\bigcap_{i\le n}Y_i$
contains $K$ and
\[
 X\cup Y=\bigcap_{i\le n}(X\cup Y_i)\eqstar\omega,\qquad
 X\cap Y=\bigcap_{i\le n}(X\cap Y_i)\eqstar X\cap K=K .
\]
Hence $\LL^*(K)$ is Boolean and $K$ is hyperhypersimple.
Apply Theorem~\ref{thm:orbit} to $K$. The resulting automorphism
$\Phi$ preserves finite meets, so $A\subseteq\Phi(K)=\bigcap_{i\le n}\Phi(H_i)$.
\end{proof}

\section{The Lean formalization}\label{sec:lean}

The companion file \leanfile\ formalizes Theorem~\ref{thm:main},
including both index maps and preservation of union and intersection.
It consists of 6,455 lines of Lean~4 and imports only \code{Init}.
The formalization does not include the consequences in
Section~\ref{sec:consequences}.

\subsection{Sets, quotients and jumps}
A set is a predicate on the natural numbers. The relation
\code{Included} is eventual implication and \code{ModEq} is
mutual eventual implication. The type \code{Above C A} consists
of sets satisfying the predicate $C$ and containing $A$ pointwise.
The quotient by \code{ModEq} is \code{LStar C A}. A value of type
\code{StarIso C A B} supplies forward and backward maps between
the two quotients, both inverse laws, and the equivalence of order
comparisons. In particular, the codomain for our isomorphism takes
$B=\D$.

The construction is first implemented using a concrete oracle
machine. A second description of relative enumerability, in the
namespace \code{Soare.Standard}, uses the normal form
\[
  \code{REin}\ X\ S\quad\Longleftrightarrow\quad
  \exists r\text{ primitive recursive in }X\quad
  \forall x\ \bigl[x\in S\ \longleftrightarrow\
          \exists t\ r(\langle x,t\rangle)=1\bigr].
\]
Here $\langle x,t\rangle=(x+t)^2+x+1$, with projections given by
bounded search. The primitive recursive basis includes the
characteristic function of $X$. The equivalence
\code{ordinary_iff} (line 5987) is proved by compiling the primitive
recursive operations to programs and, conversely, by coding bounded
computations in finite tables. The predicate \code{Turing C E}
requires that both $C$ and its complement be c.e. in $E$.

The most explicit theorem is \code{Soare.Standard.soare_diagonal}
(line 6391). It takes an oracle numbering $(V^X_e)$ satisfying
\code{Acceptable}. For each fixed $X$ the relation $x\in V^X_e$
must be c.e. in $X$ uniformly in $(e,x)$, and for every $X$-c.e.
binary relation $R$ there must be a primitive recursive $f$ with
\[
                  V^X_{f(n)}=\{x:R(n,x)\}\qquad(n\in\omega).
\]
This quantifies over $X$ before choosing $f$. The concrete program
numbering satisfies both requirements by \code{programs_acceptable}.
Writing $K_V(X)=\{e:e\in V^X_e\}$, the three hypotheses about $A$
are exactly
\[
  (\exists a)\ V^\D_a=A,\qquad
  (\forall b)(\exists x\ge b)\ x\notin A,\qquad
  K_V(K_V(A))\leT K_V(K_V(\D)).
\]
The predicate \code{GraphIn} says that the graph of a total function
is c.e. in the given oracle. Searching that graph computes the
function in the oracle. The conclusion uses \code{Represents} for
the specified set itself, so the inverse representative contains
$A$ literally, as in~\eqref{eq:main}.

\subsection{Correspondence with the proof}
The formal proof separates the finite combinatorics from the
programs that realize the construction. The two sides are the
Boolean values \code{false} and \code{true}, respectively. A state
records the parent depths of positive coordinates, skipping test
levels. The structure \code{Rates} packages the convergence of the
array and the two consequences of domination needed for the
$\Hit$ and simultaneous $\Probe$ searches. The formal action bound
is \code{cap}, and largeness is \code{Big}.

\begin{table}[htbp]
\caption{Line numbers in \leanfile\ refer to the first entry in each row.}\label{tab:lean}
\centering\small
\renewcommand{\arraystretch}{1.11}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrl@{}}
\toprule
Argument & Line & Declarations\\
\midrule
Lemma~\ref{lem:dom} & 3831 & \code{total_jump}, \code{Low}$_2$\code{.totals}, \code{Low}$_2$\code{.domination}\\
Lemmas~\ref{lem:colors}, \ref{lem:project} & 462 & \code{force_witness}, \code{either_safe}, \code{Safe.project}\\
Lemma~\ref{lem:extend} & 1108 & \code{Reg.extend_one}\\
Observations & 1187 & \code{Available}, \code{Fresh}, \code{Hit}, \code{Probe}\\
Lemmas~\ref{lem:scan}--\ref{lem:successful} & 1409 & \code{Rates.scan}, \code{Rates.success}, \code{GoodGroup.accurate}\\
Lemma~\ref{lem:cap} & 1596 & \code{bounded_group}, \code{cap_fresh}, \code{promote_copy}\\
Stage rule & 1652 & \code{Free}, \code{route}, \code{act_spec}\\
History & 1944 & \code{Agree.action}, \code{run_step}\\
Lemma~\ref{lem:stop} & 2041 & \code{Follows.stops}, \code{Follows.resident}, \code{Follows.external}\\
Lemmas~\ref{lem:limited}--\ref{lem:cover} & 2206 & \code{Follows.limited}, \code{Follows.trap}, \code{Follows.cover}\\
Lemmas~\ref{lem:copy}--\ref{lem:rare} & 2409 & \code{Selected.some_copy}, \code{Accurate.rare}\\
Proposition~\ref{prop:advance} & 2492 & \code{Selected.advance}, \code{Selected.neutral}\\
Lemma~\ref{lem:transfer} & 2570 & \code{Branch.transfer}\\
The quotient & 2675 & \code{lists_induce}, \code{Branch.equal_order}, \code{Branch.exhaust}\\
Effectiveness & 5024 & \code{run_program}, \code{bounds}, \code{supply}\\
Index maps & 5381 & \code{Branch.computes}, \code{soare_indices}\\
\bottomrule
\end{tabular*}
\end{table}

The four fields of \code{Selected} are the conditions in
Section~\ref{sec:branch}. The proof of \code{Selected.advance}
uses \code{Accurate.rare} to rule out terminals.
The proof of \code{Branch.computes} checks the least choices along
a finite path without deciding selection.

Some definitions use classical choice. Computability is proved
separately by exhibiting programs. For example, \code{Agree.action}
shows that histories agreeing through $s$ yield identical actions
at $s$. Thus one can append one snapshot at a time by recursion.
The theorem \code{run_program} supplies the program, and \code{bounds}
applies domination to the computable history to establish \code{Rates}.

Table~\ref{tab:lean} gives the locations of these arguments and of
the main combinatorial lemmas in the source file.

\begin{samepage}
The machine theorems \code{Soare.soare} and \code{Soare.soare_indices}
give the order isomorphism and its index maps. In the standard
namespace, \code{soare_lattice} (line 6215) uses relatively c.e.
complete sets under primitive recursive many-one reductions for
the successive jumps. In \code{soare_diagonal}, completeness of the
diagonal jumps allows a change of numbering. If $f$ translates to
the machine numbering and $g$ translates back, an index map $H$
becomes $g\circ H\circ f$. Both translations are primitive recursive
by specialization.\par
\end{samepage}

\subsection{Reproducibility}
The Lean source and verification records are available at
\begin{center}
\small\url{https://github.com/Keshav-Srinivasan-mathematician/soares-conjecture}
\end{center}
The SHA-256 digest of the version of \leanfile\ in Table~\ref{tab:lean} is
\begin{center}
\code{9a09b2f8b22d11dd4a25369d975a51c9c9e194e1b3ee3b956bd2947fe38e1ec5}
\end{center}
\begin{samepage}
To check the source with Lean~4.34.1, run the following in its directory.
\begin{center}
\code{lean -t0 -DwarningAsError=true Soare.lean}
\end{center}
\end{samepage}
No Mathlib or project setup is required. The file \code{verification.txt}
records successful WebAssembly runs of Lean~4.34.1 and~4.33.0. The
final commands print the four statements and their axiom dependencies.
All four use only \code{propext} (propositional extensionality),
\code{Classical.choice} and \code{Quot.sound} (quotient soundness).

\begin{samepage}
\subsection{Checking the exported proof terms}
The file \code{replay/Proof.ndjson} contains the four theorems and
their transitive dependencies, exported from Lean~4.34.1. With the
\href{https://lean-lang.org/doc/reference/latest/External-Kernels/}{external kernels}
distributed with Lean~4.36.0, run these commands in \code{replay}.
\begin{center}
\begin{tabular}{@{}l@{}}
\code{con-ron --verified --jobs=2 Proof.ndjson}\\
\code{nanoda_bin nanoda.json}
\end{tabular}
\end{center}
Both logs record acceptance of the exported terms. The Nanoda configuration
permits only the three axioms listed above. Its log also displays the
statements and central definitions. Comparing the formal statement with
Theorem~\ref{thm:main} requires inspection of the source definitions.
See \code{replay/README.md} for the export procedure.\par
\end{samepage}

\pagebreak[3]
\begin{samepage}
\section*{AI Disclosure}
GPT-6.3 Astra was used in developing the proof of Soare's Conjecture
and the accompanying Lean formalization. GPT-6.3 Astra Pro was also
used to organize, draft, revise, and check the exposition and its
correspondence with the Lean formalization. The author is responsible
for the mathematical content, the references, and the decision to
publish the paper and the code. The precise scope of the formal
development and its reproducibility procedures are described in
section~\ref{sec:lean}.
\end{samepage}


\begin{thebibliography}{99}
\bibitem{Cholak}
P.~A. Cholak,
\emph{Automorphisms of the lattice of recursively enumerable sets},
Mem. Amer. Math. Soc. \textbf{113} (1995), no.~541, viii+151~pp.

\bibitem{CDG}
P. Cholak, R. Downey and N. Greenberg,
\doi{10.1017/jsl.2025.10146}{\emph{Low$_2$ computably enumerable sets
have hyperhypersimple supersets}},
J. Symbolic Logic, published online 23 September 2025, 1--35.
\href{https://arxiv.org/abs/2412.01939v3}{arXiv:2412.01939v3}.

\bibitem{CDH}
P.~A. Cholak, R. Downey and L.~A. Harrington,
\doi{10.2178/bsl/1208358844}{\emph{The complexity of orbits of
computably enumerable sets}}, Bull. Symbolic Logic \textbf{14}
(2008), no.~1, 69--87.

\bibitem{CE}
P. Cholak and R. Epstein,
\doi{10.3233/COM-160053}{\emph{Computably enumerable sets that are
automorphic to low sets}}, Computability \textbf{6} (2017), no.~1, 23--45.

\bibitem{CH}
P.~A. Cholak and L.~A. Harrington,
\doi{10.2307/421206}{\emph{Definable encodings in the computably
enumerable sets}}, Bull. Symbolic Logic \textbf{6} (2000), no.~2,
185--196.

\bibitem{DJS}
R.~G. Downey, C.~G. Jockusch, Jr., and P.~E. Schupp,
\doi{10.1142/S0219061313500050}{\emph{Asymptotic density and computably
enumerable sets}}, J. Math. Log. \textbf{13} (2013), no.~2, 1350005, 43~pp.

\bibitem{Friedberg}
R.~M. Friedberg,
\doi{10.2307/2964290}{\emph{Three theorems on recursive enumeration.
I. Decomposition. II. Maximal set. III. Enumeration without duplication}},
J. Symbolic Logic \textbf{23} (1958), no.~3, 309--316.

\bibitem{HS}
L. Harrington and R.~I. Soare,
\doi{10.1090/S0894-0347-96-00181-6}{\emph{The $\Delta^0_3$-automorphism
method and noninvariant classes of degrees}},
J. Amer. Math. Soc. \textbf{9} (1996), no.~3, 617--666.

\bibitem{Lachlan}
A.~H. Lachlan,
\doi{10.2307/2270328}{\emph{Degrees of recursively enumerable sets which
have no maximal supersets}}, J. Symbolic Logic \textbf{33} (1968),
no.~3, 431--443.

\bibitem{LachlanLattice}
A.~H. Lachlan,
\emph{On the lattice of recursively enumerable sets},
Trans. Amer. Math. Soc. \textbf{130} (1968), 1--37.

\bibitem{LSS}
M. Lerman, R.~A. Shore and R.~I. Soare,
\doi{10.1007/BF02761377}{\emph{$r$-Maximal major subsets}},
Israel J. Math. \textbf{31} (1978), 1--18.

\bibitem{Maass}
W. Maass,
\doi{10.1090/S0002-9947-1983-0704618-2}{\emph{Characterization of
recursively enumerable sets with supersets effectively isomorphic to
all recursively enumerable sets}},
Trans. Amer. Math. Soc. \textbf{279} (1983), no.~1, 311--336.

\bibitem{Maass84}
W. Maass,
\doi{10.2307/2274090}{\emph{On the orbits of hyperhypersimple sets}},
J. Symbolic Logic \textbf{49} (1984), no.~1, 51--62.

\bibitem{Shoenfield}
J.~R. Shoenfield,
\doi{10.2307/2272046}{\emph{Degrees of classes of RE sets}},
J. Symbolic Logic \textbf{41} (1976), no.~3, 695--696.

\bibitem{Soare82}
R.~I. Soare,
\doi{10.1016/0003-4843(82)90016-X}{\emph{Automorphisms of the lattice
of recursively enumerable sets. Part II. Low sets}},
Ann. Math. Logic \textbf{22} (1982), no.~1, 69--107.

\bibitem{Soare87}
R.~I. Soare,
\emph{Recursively Enumerable Sets and Degrees},
Perspectives in Mathematical Logic, Springer-Verlag, Berlin, 1987.
\end{thebibliography}
\end{document}